\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=28mm,bottom=30mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{HTML}{194E67}
\usepackage[colorlinks,allcolors=ink,pdftitle={From Group Rings to Laurent Cancellation}]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{ex}[thm]{Example}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\G}{\mathbb G_m}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\id}{\mathrm{id}}
\newcommand{\pr}{\mathrm{pr}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\title{\bfseries From Group Rings to Laurent Cancellation}
\author{}\date{}
\begin{document}
\maketitle
\vspace{-3.5em}
\begin{abstract}
Krempa proved that two rings which become isomorphic after adjoining
the same positive finite number of central Laurent variables already
become isomorphic after adjoining one. We extend the coordinate argument
to arbitrary schemes over an arbitrary base. Given two presentations
$X\times\G^2\simeq Y\times\G$, we construct a unit which is a coordinate
in both. Its fiber at $1$ identifies $X\times\G$ with $Y$.
The construction commutes with base change and works in the presence
of nilpotents. As an application we examine the proposed hierarchy of
torus stabilizations in Dubouloz's Theorem~3.1. One factor suffices by
shortening. For the specific bundles of rank at least two, an explicit
integral change of basis gives an isomorphism over the base even before
stabilization. We explain why the rank-one examples behave differently.
\end{abstract}

\section{How many Laurent variables matter?}\label{intro}

Setting $t=1$ in $A[t^{\pm1}]$ recovers $A$. The difficulty in recovering
$A$ from the ring alone is that another Laurent presentation singles out
another unit. There is no reason for the two fibers at $1$ to agree.
With two variables on one side and one on the other, there is enough
freedom to choose a new fiber that works for both presentations.

Write $T=\mathbb G_{m,S}$, take products over $S$, and put $T^0=S$.
A coordinate on a product $D\times T$ will mean a map $u$ to $T$ for
which $(\pr_D,u)$ is an automorphism. Here is the geometric form of
the construction.

\begin{thm}[Common coordinate]\label{main}
Let $S$ be any scheme and let $F:X\times T^2\longrightarrow Y\times T$
be an isomorphism of $S$-schemes. There are automorphisms $A$ over
$X$ and $B$ over $Y$ of the respective products such that
\[
             B\circ F\circ A^{-1}:(X\times T)\times T
                    \longrightarrow Y\times T
\]
preserves the last projection to $T$. In particular $X\times T\simeq_S Y$.
With a fixed choice of integer bases as in Section~\ref{global}, the
automorphisms and the resulting isomorphism commute with every change
of base $S'\to S$.
\end{thm}

\begin{cor}[Shortening]\label{short}
For any two $S$-schemes $X,Y$ and any finite $n\ge1$,
\[
 X\times T^n\simeq_S Y\times T^n
       \quad\Longleftrightarrow\quad X\times T\simeq_S Y .
\]
If $p>q\ge1$ are finite, then $X\times T^p\simeq_S Y\times T^q$
implies $X\times T^{p-q}\simeq_S Y$.
\end{cor}
\begin{proof}
Whenever $p\ge2$ and $q\ge1$, apply Theorem~\ref{main} to
$X\times T^{p-2}$ and $Y\times T^{q-1}$. This lowers both exponents by
one. Iterate until only one common factor remains in the equal case,
or until the smaller exponent vanishes in the unequal case. Taking
products with identities gives the converse in the equal case.
\end{proof}

Thus every $X\times T$ has cancellation against any finite power of $T$.
The same reasoning gives $X\times H^2\simeq_S Y\times H\Rightarrow
X\times H\simeq_S Y$ for $H=T^r$, $0<r<\infty$. These conclusions
concern isomorphism classes. Even after the last projection has been
aligned, an isomorphism over $T$ may vary with the parameter.

\subsection{The coefficient problem}

Let $C$ be infinite cyclic. In Krempa's account of Sehgal's questions
\cite{Sehgal}, Problem~26 asks whether $A[C]\simeq B[C]$ forces
$A\simeq B$, and Problem~27 asks about invariance of a commutative
noetherian ring \cite[pp.~8, 15]{K82}. Krempa's two-page paper
\cite{K81} answers the latter negatively with commutative domains of
dimension two built from powers of an invertible ideal. Its note added
in proof points to Yoshida's two-dimensional example
\cite[p.~779]{Y}. On p.~16 of \cite{K82}, Krempa observes that working
with algebras over a commutative ring gives geometric applications, and
in a separate addition in proof connects Problem~27 with Yoshida.
In the introduction to \cite[p.~60]{K87} he explicitly interprets the
group rings as multidimensional torus extensions and describes reduction
to a one-dimensional torus.

The result for a \emph{fixed pair} of rings is already
\cite[Lemmas 3.2 and 3.6]{K82}. The alignment of a generator under
changes of coordinates on both sides appears in
\cite[Lemma 2.4]{K87}. Section~\ref{affine} explains the relative affine
consequence. The extension developed in Section~\ref{global} keeps
both projections on the common scheme. Its key point is that the
partitions used to select coordinates descend along \emph{both}
projections, even if neither base is quasi-compact or separated.

\subsection{Geometric versions of the question}

For an affine domain of dimension one over a field of characteristic
zero, Yoshida states one-variable invariance in Proposition~4.2(1)
\cite[p.~776]{Y}. The standing convention at the start of his
Section~4 also assumes all roots of unity. His Section~5 explicitly
fixes a coefficient domain $D$ containing a field of characteristic zero
and works with $D$-isomorphisms.

Freudenburg \cite[pp.~1--2, Theorem 4.3(c)]{F} works with domains
containing a given domain $R$ and isomorphisms over $R$. For $R$ a
field, he proves cancellation in transcendence degree one, for any finite
number of variables, without finite generation or a restriction on
characteristic. The preprint relates the question to Speyer's question
for cluster algebras and reports no known failure in the general domain
setting. The rings of \cite{K81} fit that broader setting already for
$R=\Z$. This observation leaves the cluster algebra restriction open
as far as that example is concerned.

Dubouloz \cite[pp.~2622--2623]{D} discusses products with tori of
arbitrary finite rank over $\C$. His Proposition~1.2 proves descent of
the given total-space isomorphism for Zariski locally trivial torus
bundles over smooth varieties when at least one base is of log-general
type. Dubouloz and Poloni \cite[p.~1]{DP} formulate the one-factor
problem for complex affine varieties explicitly in terms of coefficient
rings. Their Proposition~2(2) constructs cylinder isomorphisms for a
family defined using semi-invariants, under an equality of gcd's.
Both papers refer to Freudenburg. We use the numbering and introductory
remarks of the specified preprints for \cite{F,DP} throughout.

The number of factors matters in assessing proposed examples.
Section~\ref{bundles} separates the general shortening obstruction from a
second calculation particular to \cite[Theorem 3.1]{D}. Section~\ref{last}
gives a direct geometric check of what survives, including the obstruction
to removing the last factor.

\section{Reading the group-ring lemmas over a base}\label{affine}

All rings and homomorphisms are unital. Apart from the discussion of
the original group-ring results, rings are commutative. For a $k$-algebra
$A$ over a commutative ring $k$ set
\[
 L_n(A)=A[\Z^n]=A[t_1^{\pm1},\ldots,t_n^{\pm1}]
             = A\otimes_k k[\Z^n].
\]
For $S=\Spec k$, $X=\Spec A$, this is the ring of $X\times T^n$.
The variables correspond to a basis of the character lattice $\Z^n$.
A $k$-isomorphism respects the structure maps, even with kernels.
An abstract ring isomorphism can move scalars, as complex conjugation does.

\subsection{Two projections and three invariance properties}

Fix $n\ge1$ and a $k$-isomorphism $\phi:L_n(A)\to L_n(B)$, with
target variables $u_i$. Write $Y=\Spec B$ and
$\Phi:Y\times T^n\to X\times T^n$ for the induced map. Write $p$ for projection to the
coefficient scheme and $q$ for projection to the torus. Each condition
below defines a property of $A$ when required for all $B,\phi$
\cite[pp.~60, 64--66]{K87}.
\begin{description}
\item[Invariance.] There exists a $k$-isomorphism $A\simeq B$,
equivalently an $S$-isomorphism $Y\simeq X$.
\item[Strong invariance.] Some $B$-automorphism $\sigma$ of $L_n(B)$
satisfies $\sigma\phi(t_i)=u_i$ for every $i$. Equivalently some
$Y$-automorphism $H$ of $Y\times T^n$ satisfies $q_X\Phi H=q_Y$.
\item[Total invariance.] One has $\phi(A)=B$. Equivalently
$p_X\Phi=f p_Y$ for an isomorphism $f:Y\to X$.
\end{description}
Indeed, the second equivalence reverses compositions under $\Spec$,
and the third takes $f^*=\phi|_A$. In the third case replacing the
coefficient map of $\phi$ by the identity of $B$ gives a $B$-automorphism
$u_i\mapsto\phi(t_i)$, whose inverse works in the second case. The
second case gives the first by quotienting by the variables minus one.

In the absolute commutative setting, Krempa
\cite[Theorems 2.3, 2.5, 2.6]{K87} proves the equivalence of rank one, every
positive finite rank and some such rank for each property. Yoshida's \emph{strongly torus
invariant} \cite[p.~769]{Y} corresponds to \emph{total} invariance in
rank one, the condition of geometric descent along $p$.

Equivariance for translation on the torus with group fixed forces
$\Phi(y,t)=(f(y),a(y)t)$ by translating the identity section. The
inverse gives the inverse of $f$. Inversion preserves $p$ but fails
this equivariance. On $T^2$ over a field, $(y,t)\mapsto(yt,t)$
preserves $q$ and fails to descend along $p$. Swapping factors even
prevents alignment of $q$ by a source automorphism over $Y$ alone.

\subsection{A substitution lemma}\label{substitution}

For a ring $R$ and a unit $f=\sum a_i z^i$ in $R[z^{\pm1}]$, reduction
to the residue field at each prime gives a single nonzero monomial.
Indeed, over a field the difference between largest and smallest
exponents is additive under multiplication of nonzero Laurent
polynomials. Denote the \emph{signed} exponent by $\deg_z f$ at that
prime. It is additive on units. Its locus of value $i$ is $D(a_i)$.
These opens are disjoint and cover $\Spec R$, so each is also closed.

\begin{lem}\label{nil}
If $\deg_z f=1$ everywhere, substitution $z\mapsto f$ is an
$R$-algebra automorphism. The same holds for degree $-1$.
\end{lem}
\begin{proof}
In degree one $a_1$ is a unit. The remaining coefficients are
nilpotent and generate a nilpotent ideal $I$ (sum their nilpotence
indices). Put $L=R[z^{\pm1}]$. The substitution
$\sigma(z)=a_1^{-1}f$ reduces to the identity modulo $IL$, including
on $z^{-1}$. Thus the $R$-linear map $N=\sigma-\id$ satisfies
$N(I^jL)\subset I^{j+1}L$. If $I^m=0$, the inverse of $\sigma$ as a
linear map is $\sum_{j=0}^{m-1}(-N)^j$. A bijective ring homomorphism
is an isomorphism. Composing $\sigma$ with the scaling $z\mapsto a_1z$
on its input gives the required substitution. In degree $-1$ apply
the result to $f^{-1}$ and use inversion.
\end{proof}

\subsection{The relative affine argument}

In \cite[pp.~12--13, 15]{K82}, Lemma~3.2 gives
$A[\Z^2]\simeq B[C]\Rightarrow A[C]\simeq B$, and Lemma~3.6 gives
the equivalence of isomorphism in one, some positive finite, and all
positive finite ranks for a fixed pair $A,B$. These are statements
about abstract rings allowing noncommutative coefficients, with group
variables commuting with the coefficients. We record how to keep a
base ring in the commutative case.

\begin{prop}\label{aff}
If $L_2(A)\simeq_k L_1(B)$ then $L_1(A)\simeq_k B$. In particular
$L_n(A)\simeq_k L_n(B)$ for any one $n\ge1$ implies
$L_1(A)\simeq_k L_1(B)$.
\end{prop}
\begin{proof}
Use the given isomorphism to write a single $k$-algebra
\[
             E=A[x_1^{\pm1},x_2^{\pm1}]=B[y^{\pm1}].
\]
The zero ring case is immediate. Every idempotent in a Laurent
extension comes from its coefficients. Indeed it agrees with its
evaluation at all variables equal to $1$ over every residue field,
since the extensions there are domains. The difference has finitely
many nilpotent coefficients and so is nilpotent. Idempotents $e,e'$
differing by a nilpotent coincide, since $e(1-e')$ and $e'(1-e)$
are then nilpotent idempotents. Thus the idempotents of $E$ belong to
both $A$ and $B$.

Split by the finitely many values $(a,c)=(\deg_y x_1,\deg_y x_2)$
on $\Spec B$. By the clopen--idempotent correspondence these are
simultaneous product decompositions. Work on one summand, retaining
the notation. By additivity the $y$-degree on the left character
lattice is $(i,j)\mapsto ai+cj$. We need a primitive vector in its
kernel so that the corresponding monomial can serve as one of the two
variables. If $(a,c)\ne(0,0)$, put $g=\gcd(a,c)>0$, choose
$ha+jc=g$, and set
\begin{equation}\label{basis}
        r=x_1^h x_2^j,\qquad z=x_1^{-c/g}x_2^{a/g}.
\end{equation}
The exponent matrix has determinant one. For $(0,0)$ put
$(r,z)=(x_1,x_2)$. In either case $\deg_y z=0$ and
$E=D[z^{\pm1}]$ with $D=A[r^{\pm1}]$.
Refine by $b=\deg_z y$ on $\Spec D$. Again every cutting idempotent
lies in both coefficient rings. On each piece put
\begin{equation}\label{common}
                   u=y z^{1-b}.
\end{equation}
Then $\deg_y u=1$ and $\deg_z u=1$. Lemma~\ref{nil} gives
$E=B[u^{\pm1}]=D[u^{\pm1}]$. Consequently the natural maps
\[
                  D\longrightarrow E/(u-1)\longleftarrow B
\]
are isomorphisms. They respect $k$ because the images of $k$ in $E$
agreed from the start and each projection $E\to eE$ uses the
structure map with unit $e$. Reassemble the finite product, identifying
each surviving $r$ with a formal Laurent variable on that summand.
The iteration in Corollary~\ref{short} now applies to affine schemes.
\end{proof}

Krempa \cite[Lemma 2.1]{K82} splits the isomorphism into elementary
pieces, where group elements have monomial images up to central units
and prime-radical errors. His Lemma~3.2 selects a basis element in the
kernel of the exponent homomorphism. The degree in \cite[p.~10]{K82}
takes an absolute value. His correction in Lemma~2.6 uses the signed
exponent of the inverse substitution, our $b$. Corollary~2.5 there first normalizes a
generator. Formula~\eqref{common} retains the errors on both sides
and uses our Lemma~\ref{nil} twice, in the role of the degree-one
criterion of \cite[Theorem 2.3]{K82}. Over a nonreduced
ring a unit of degree zero, such as $1+\epsilon y$ for
$0\ne\epsilon$ with $\epsilon^2=0$, need not come from $B$.

\section{A common fiber over an arbitrary scheme}\label{global}

Passing to global rings in Proposition~\ref{aff} would lose the
projections. For example, a projective line and a point over a field
have identical rings of global functions. Instead, a unit on an
$S$-scheme $W$ will be used precisely as a morphism $W\to T$.

\begin{lem}\label{fiber}
Let $D$ be any $S$-scheme. A unit $f$ on $D\times T_z$ defines a
locally constant integer $\deg_z f$ on $D$ by its exponent on each
residue-field fiber. This operation is additive on units and pulls back
along every $D'\to D$. If the degree takes values in $\{1,-1\}$, then
$f$ is a coordinate.
\end{lem}
\begin{proof}
On every affine open of $D$ the calculation preceding Lemma~\ref{nil}
applies. An extension of residue fields preserves the unique nonzero
monomial's exponent. This proves compatibility on overlaps and under
pullback. Refine the cover to affine opens of constant sign. On each
open the map $(\pr_D,f)$ has an inverse over that open by
Lemma~\ref{nil}. Two inverses restrict to inverses of the same map
over the entire intersection, hence agree there. They glue.
\end{proof}

\begin{lem}\label{clopen}
Every locally constant function with values in a discrete set on
$D\times T^m$ is pulled back uniquely from $D$.
\end{lem}
\begin{proof}
Restrict along the identity section. Each fiber over a point of $D$
is the spectrum of a Laurent polynomial domain over its residue field,
hence connected. The function is constant there, so the pullback of
the restriction agrees everywhere. The section gives uniqueness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Let $W=X\times T^2$, with projection $p$ and coordinates $x_1,x_2$.
Transport the other presentation by $F$, writing $q=\pr_Y F$ and
$y=\pr_T F$. We shall regard functions on either base as pulled back
to $W$ when forming partitions.

Apply Lemma~\ref{fiber} in the $Y$-presentation to $x_1,x_2$.
The pair $(a,c)$ of $y$-degrees gives a partition of $W$ by clopen
level sets. By Lemma~\ref{clopen} the same pair descends to $X$.
Thus each piece is both the full product over an open of $X$ and
the full product over an open of $Y$. These agree as open subschemes
of $W$, including their nilpotent structure. There is no finiteness
requirement on the partition.

For every nonzero integer pair fix once and for all the
B\'ezout choice in \eqref{basis}. Use that formula on the corresponding
piece and the identity change on the zero piece. The changes and their
inverse monomials glue over the disjoint opens of $X$. We obtain an
$X$-isomorphism $(p,r,z)$ with the product and $\deg_y z=0$.
Now write $D=X\times T_r$, so $(p,r)$ presents $W$ as $D\times T_z$.

Compute $b=\deg_z y$ on $D$. Its pullback to $W$ descends to $Y$
by Lemma~\ref{clopen}. This second descent ensures that the exponent
$1-b$ in \eqref{common} is constant on every $y$-fiber as well as on
every $z$-fiber. Define $u$ by that formula on the clopen pieces.
On the two kinds of fiber, respectively,
\[
          \deg_y u=1+(1-b)\cdot0=1,\qquad
          \deg_z u=b+(1-b)=1 .
\]
Lemma~\ref{fiber} gives automorphisms
\[
 A=(p,r,u):W\longrightarrow X\times T^2,\qquad
 B=(q,u)\circ F^{-1}:Y\times T\longrightarrow Y\times T .
\]
They lie over $X$ and $Y$ respectively. Since $\pr_T BF=u$ and
$u$ is the last component of $A$, the asserted alignment follows.

Pull the aligned isomorphism back along $1:S\to T$. Equivalently,
the same closed subscheme $W\times_{u,T,1} S=V(u-1)$ maps
isomorphically to $D$ by $(p,r)$ and to $Y$ by $q$. This uses
closedness of the unit section of the split torus. If $W$ is empty
both bases are empty by the original sections.

Under any base change the original degrees pull back by
Lemma~\ref{fiber}. Descent of a locally constant function was by
restriction along a section, so the level sets pull back too, possibly
becoming empty. With the choices fixed, $r,z$, then $b,u$, are
therefore the pulled-back data. Inverses and the final fiber product
commute with base change, proving the last assertion.
\end{proof}

\begin{ex}
Let $D=\coprod_{m\ge2}\Spec K[\epsilon]/(\epsilon^m)$ for a field $K$.
The functions $z^m$ on the respective pieces define a unit with
unbounded degrees. The coordinate $z+\epsilon z^2$ on these pieces
has no uniform nilpotence bound for its error coefficients. At $m=2$
its fiber over $1$ is $z=1-\epsilon$. Reduction alone misses the
section. The proof uses neither a global finite Laurent expansion nor
quasi-compact intersections of affine opens.
\end{ex}

\section{How soon do the torus bundles become isomorphic?}\label{bundles}

In the rest of the paper varieties are over $\C$ and $T=\G$ over
$\C$. For a line bundle $L$ write $L^\times$ for the complement of
its zero section. For a column $p$ of $n$ classes in $\Pic(U)$ write
$P(p)$ for the fiber product over $U$ of the corresponding punctured
line bundles. These are principal $T^n$-bundles with the usual scalar
actions. We write Picard groups additively.

\subsection{The two versions of the assertion}

Let $U=\PP^\kappa\setminus H$, where $\kappa\ge2$ and $H=V(F)$ is a
smooth hypersurface of degree $\ell\ge\kappa+2$. Write
$h=[\OO(1)|_U]$. Then
\[
                     \Pic(U)=(\Z/\ell\Z)h .
\]
Indeed the hypersurface is irreducible, since two positive-degree
components would intersect and give singular points. Taking closures
of Weil divisors shows that restriction is surjective on class groups,
with kernel generated by the omitted hypersurface (subtract the same
principal divisor on projective space). Both varieties are smooth, so
these are the Picard groups.

In \cite[Theorem 3.1, pp.~2635--2636]{D}, the degree is
$\ell=\ell_1\cdots\ell_n$ for distinct primes
$5\le\ell_1<\cdots<\ell_n$, with $n\ge2$. In additive notation the data are
\begin{equation}\label{data}
 \operatorname{ord}(p_i)=\ell_i,\qquad q_i=r_i p_i,\qquad
              2\le r_i\le\ell_i-2,\qquad P=P(p),\quad Q=P(q).
\end{equation}
We read the exponentials in the description of roots of unity with
the imaginary unit inserted. Equivalently, take a generator in the
$i$th prime-order factor and its $r_i$th power. The argument works
for every such choice.

The theorem asserts that $P\times T^s$ and $Q\times T^s$ are
nonisomorphic for $0\le s<n$, and isomorphic over $U$ for $s=n$.
Both the paragraph preceding the theorem and its proof specify
abstract varieties for the negative assertion. The preprint
\cite[Theorem 10, p.~8]{D0} uses $r,d,d_i,k_i$ for
$\kappa,\ell,\ell_i,r_i$ and allows $n=1$. The published theorem adds
a consequence for the cylinders over the case $s=n-1$.
We first test the range $1\le s<n$, then the endpoint $s=0$.

\subsection{What shortening alone gives}

The positive assertion follows from the fiber product argument of
\cite[Section 3.1]{D}. More generally, if the entries of $p$ and $q$
generate the same subgroup of $\Pic(U)$, pulling back to $P$ trivializes
every line bundle in that subgroup. Indeed each factor has its tautological
nowhere vanishing section there, and tensor products and duals preserve
triviality. The same holds over $Q$. Hence
\begin{equation}\label{stable}
                P\times T^n\simeq_U P\times_U Q\simeq_U Q\times T^n .
\end{equation}
In \eqref{data} each pair $p_i,q_i$ already generates the same subgroup.

Here $U=D_+(F)$ is affine. Both bundle projections are affine because
they are so over a trivializing cover of the target. Thus $P,Q$ are
affine, and we may apply Proposition~\ref{aff} with $k=\Gamma(U,\OO_U)$
to \eqref{stable}. It gives
\[
                 P\times T^s\simeq_U Q\times T^s\qquad(s\ge1).
\]
Corollary~\ref{short} over $S=U$ gives the same inference without
affineness. Already the relative affine consequence of Krempa's proof
excludes a first isomorphism at $n\ge2$, even if only an abstract
isomorphism over $\C$ were sought. This inference says nothing about
$s=0$.

\subsection{An isomorphism before stabilization}

For an integral base variety $U$, the criterion of
\cite[Section 1.1]{D} for these bundles reads
\begin{equation}\label{orbit}
 P(p)\simeq_U P(q)\quad\Longleftrightarrow\quad
                 q=Mp\quad\text{for some }M\in\GL_n(\Z).
\end{equation}
To see this directly, trivialize both bundles on common affine opens.
Over a domain all units in a Laurent ring are monomials times coefficient
units, by passing to the fraction field and treating one variable at
a time. An isomorphism and its inverse therefore have inverse exponent
matrices. Changes of trivialization are translations, so the matrices
agree on overlaps and there is a single $M$ by irreducibility. In row
$i$ the monomial has transition functions for
$\bigotimes_j L_j^{\otimes M_{ij}}$, where $[L_j]=p_j$. Its local
unit multipliers identify this bundle with the one of class $q_i$.
Conversely, choose these line bundle identifications and apply them to
the tensor monomials in nonzero vectors, using dual vectors for
negative powers. Locally one undoes the multipliers and applies
$M^{-1}$, giving a regular inverse.

There is a general reason for a single orbit here. By Oancea's
Theorem~1.1(i) \cite[p.~128]{O}, generating tuples of a finitely
generated abelian group are Nielsen equivalent once their length
exceeds its minimum number of generators. In additive notation the
elementary operations are integral changes of basis. The subgroup in
\eqref{data} is cyclic of order $\ell$, so length two already exceeds
that minimum. In particular this application of the generating-tuple
theorem does not require the shortening theorem. We give a direct
construction to exhibit the isomorphism on the stated bundles.

\begin{lem}\label{crt}
Let $p$ be a column of length $n\ge2$ in an abelian group with
pairwise coprime finite orders $m_i>1$. For any $r_i$ prime to $m_i$
there exists $M\in\SL_n(\Z)$ such that $(Mp)_i=r_i p_i$ for every $i$.
\end{lem}
\begin{proof}
On two entries of orders $m,l$ prescribe multipliers $r,s$ respectively.
Choose $a$ by the Chinese remainder theorem and then $f$ by inversion. We require
\[
 a\equiv r\pmod m,\qquad a\equiv s^{-1}\pmod l,\qquad
 af\equiv1\pmod{ml}.
\]
The matrix
\[
                \begin{pmatrix}a&l\\(af-1)/l&f\end{pmatrix}
\]
has determinant one. Its off-diagonal entries kill the corresponding
input elements, and $f\equiv s\pmod l$. For each index in turn use
any other index as auxiliary, with multiplier $1$ on the auxiliary.
The orders stay the same. The product of the embedded matrices works.
\end{proof}

\begin{prop}\label{zero}
For the data \eqref{data} with $n\ge2$, the total spaces $P$ and $Q$
are isomorphic over $U$. In particular the asserted distinct orbits
in the proof of \cite[Theorem 3.1]{D} coincide for every $s\ge0$.
\end{prop}
\begin{proof}
Apply Lemma~\ref{crt} and \eqref{orbit}. To check descent explicitly,
write $p_i=c_i h$, $d_i=r_i c_i$ and $k=(d-Mc)/\ell\in\Z^n$.
On $U_a=U\cap\{x_a\ne0\}$ use frames $x_a^{c_i}$ and $x_a^{d_i}$
for the two lists. Put $g_{ab}=x_b/x_a$ and $f_a=F/x_a^\ell$.
Input coordinates obey $z_{a,j}=g_{ab}^{c_j}z_{b,j}$ and
$f_a/f_b=g_{ab}^\ell$. Define
\begin{equation}\label{formula}
                  w_{a,i}=f_a^{k_i}\prod_j z_{a,j}^{M_{ij}} .
\end{equation}
On overlaps the exponent of $g_{ab}$ is
$\ell k_i+(Mc)_i=d_i$, exactly the required transition. All the
functions being raised to powers are invertible. The local inverse
first divides out $f_a^{k_i}$ and then applies the monomials of
$M^{-1}$. Appending identity blocks handles every $s$.
\end{proof}

\begin{ex}[Degree $35$]\label{example}
Take $\kappa=2$, $\ell=5\cdot7$, $c=(7,5)^t$ and $(r_1,r_2)=(2,3)$.
Then
\[
 M=\begin{pmatrix}12&7\\5&3\end{pmatrix},\quad
 Mc=\binom{119}{50},\qquad d=\binom{14}{15},\qquad k=\binom{-3}{-1}.
\]
Here $\det M=36-35=1$. Suppressing the chart index, the map and
inverse are
\[
 (z_1,z_2)\longmapsto
 \left(\frac{z_1^{12}z_2^7}{f^3},\frac{z_1^5z_2^3}{f}\right),
 \qquad
 (w_1,w_2)\longmapsto
 \left(\frac{f^2w_1^3}{w_2^7},\frac{w_2^{12}}{f^3w_1^5}\right).
\]
The two factors supply each other's auxiliary coordinate.
\end{ex}

\subsection{Which structure is fixed?}

The maps \eqref{formula} intertwine the torus actions via the group
automorphism with matrix $M$. They are isomorphisms of the underlying
locally trivial bundles in the sense of \cite[Definition 1.1]{D}.
Forgetting the projections gives isomorphisms of abstract varieties.

If the structure group is fixed pointwise, an equivariant isomorphism
over $U$ is locally translation. It requires equality of the ordered
tuples. Since $(r_i-1)p_i\ne0$, appending zeros never gives equality,
even at $s=n$. Allowing a base automorphism makes no difference here,
as we verify in Section~\ref{last}. If only the action of the added
torus must be preserved, the product of \eqref{formula} with its
identity works for every $s$.

One can obtain a threshold of $n$ by adding markings. For example,
require a product over $U$ of separate isomorphisms for the $n$
labelled line bundles, allocating $s_i$ new coordinates to each pair
with $\sum s_i=s$. An unaugmented pair would require
$q_i=\pm p_i$ by \eqref{orbit}, which is impossible. One new coordinate
per pair suffices by \eqref{stable} in rank one. This restriction
prohibits precisely the mixing in Lemma~\ref{crt}. It is absent from
the full general linear group orbit test and cannot imply abstract
nonisomorphism.

\section{The last factor and the scope of the correction}\label{last}

We give a direct verification of the geometry used at rank one. It
also checks the dimension assertions independently of the orbit
calculation. Retain $U$, with no primality assumption on $\ell$.

\begin{lem}\label{log}
Let $V$ be a fiber product over $U$ of $m$ punctured line bundles,
allowing trivial ones and $m=0$. Its logarithmic Kodaira dimension is
$\kappa$. An isomorphism between two such varieties over $\C$ induces
an automorphism of $\PP^\kappa$ preserving $U$ and commuting with the
projections in the resulting square.
\end{lem}
\begin{proof}
Extend the bundles to $\OO(c_i)$ on $\PP^\kappa$. For each, compactify
the line fibers to projective lines, and take the fiber product
$\pi:\overline V\to\PP^\kappa$ of these projective bundles. Let $E$
consist of the zero and infinity sections in each direction and the
inverse image of the smooth hypersurface. This is a simple normal
crossings boundary by local triviality. The relative logarithmic top
form is trivialized by the wedge of the $dz_i/z_i$, since changing
frames adds only base differentials. Taking the determinant together
with the base logarithmic forms gives
\[
 \omega_{\overline V}(E)
  \simeq\pi^*\omega_{\PP^\kappa}(H)
  \simeq\pi^*\OO_{\PP^\kappa}(\ell-\kappa-1).
\]
Locally on the base the complete
fibers are products of projective lines, so $\pi_*\OO_{\overline V}=
\OO_{\PP^\kappa}$. Thus the logarithmic pluricanonical systems are
pullbacks of $|\OO_{\PP^\kappa}(j(\ell-\kappa-1))|$ for $j\ge1$. This proves the dimension statement.

For clarity, an isomorphism of the interiors identifies these spaces
of forms. The induced rational map of compactifications is regular at
each codimension-one point of the source by properness of the target
and the valuative criterion (the local ring is a DVR). At a boundary
divisor with parameter $t$, a pulled-back target boundary equation is
$t^e$ times a local unit at the generic point. Its logarithmic
differential is $e\,dt/t$ plus a regular differential. In a wedge at
most one $dt/t$ survives, giving at most a simple pole in top degree,
and at most a pole of order $j$ in the $j$th tensor power. There are
no interior poles. Regularity as a section of the indicated line
bundle extends across codimension two by normality. Applying the same
argument to the inverse proves the identification.

The first system already gives $\pi$ followed by a Veronese embedding.
The induced projective isomorphism carries the closure of one interior
image onto the other, and the interior images onto each other. These
are the embedded projective spaces and their opens $U$, respectively.
This proves the asserted compatibility.
\end{proof}

In particular every automorphism of $U$ (take $m=0$) fixes $h$,
since automorphisms of projective space preserve $\OO(1)$. For
\eqref{data} the total spaces with $s$ extra factors are smooth of
dimension $\kappa+n+s$. For $s=n-1$ the dimension is therefore
$\kappa+2n-1$, in place of $\kappa+n-1$ printed on p.~2636 of
\cite{D}. Their logarithmic Kodaira dimension remains $\kappa$.
They are factorial as well. Indeed the classes generate $\Pic(U)$,
so \cite[Lemma 3.2]{D} gives trivial Picard group, and the spaces
are smooth integral affine varieties. The isomorphism of their
cylinders remains valid, but the bases of these cylinders are already
isomorphic. This calculation concerns the use of Theorem~3.1 in
\cite[Section 3.2]{D}. The separate surface argument in Proposition~3.3
there, used in its preprint form in \cite[Corollary 5]{DP}, does not
use the distinct-orbit assertion.

\clearpage
\subsection{A sharp example}

Take $L=\OO(1)|_U$, and let $r$ be prime to $\ell$ with
$r\not\equiv\pm1\pmod\ell$. Then $P=L^\times$ and
$Q=(L^{\otimes r})^\times$ cannot be isomorphic even as abstract
varieties. Indeed Lemma~\ref{log} forces descent to a base automorphism,
which fixes $h$. By \eqref{orbit}, $\GL_1(\Z)=\{\pm1\}$ would then
give $rh=\pm h$. Nevertheless the fiber product \eqref{stable} gives
$P\times T\simeq_U Q\times T$. This recovers the phenomenon of
\cite[Proposition 2.1]{D} and applies equally to the rank-one case
of \cite[Theorem 10]{D0}, replacing $h$ by any generator.

For instance take $\kappa=2$, $\ell=5$, $r=2$. Let
$\tau:L^{\otimes5}\to\OO_U$ send $F$ to $1$. An explicit isomorphism is
\[
 (v,t)\longmapsto\big(v^{\otimes2}t,\ \tau(v^{\otimes5})t^2\big).
\]
In frames its exponent rows are $(2,1)$ and $(5,2)$, with determinant
$-1$. The same rows occur in Yoshida's $S=T^2X$, $Y=T^5X^2$
\cite[p.~779]{Y} and Krempa's arithmetic example \cite[p.~459]{K81}.

To see how the ideal class enters, put $K=\mathbb Q(\sqrt{-47})$,
$\alpha=(1+\sqrt{-47})/2$, $D=\Z[\alpha]$ (the ring of integers),
and $I=(2,\alpha)$. The two primes above $2$ are $I$ and its
conjugate, as $x^2-x+12$ has two distinct roots modulo $2$.
The element $b=4+\alpha$ has norm $32$ and is outside the conjugate
prime, so $bD=I^5$. No element has norm $2$, since the norm form is
$(x+y/2)^2+47y^2/4$. Thus $[I]$ has order five.

Write $A_e=\bigoplus_{i\in\Z}I^{ei}t^i\subset K[t^{\pm1}]$,
using powers of the inverse fractional ideal for negative exponents.
Krempa's substitution
\[
    t\longmapsto t^2x,\qquad x\longmapsto bt^5x^2
\]
in the ambient Laurent ring over $K$ carries $A_2[x^{\pm1}]$ onto
$A_1[x^{\pm1}]$. Indeed the coefficient ideal $I^{2i}$ at $t^ix^j$
becomes $b^j I^{2i}=I^{2i+5j}$, exactly the required ideal at the new
$t$-exponent. Unimodularity accounts for every exponent pair.

An abstract isomorphism $A_2\to A_1$ would fix $\Z$
and extend, on tensoring with $\mathbb Q$, to an automorphism
of $K[t^{\pm1}]$. The elements algebraic over $\mathbb Q$ there
are precisely $K$, so the map acts on $K$ by identity or conjugation
and sends $t$ to $ct^{\pm1}$ for $c\in K^\times$ by the unit group
modulo $K^\times$. Comparing the image of the degree-one summand with
the degree $\pm1$ summand gives $[I]^{\pm2}=[I]^{\pm1}$, since
conjugation inverts $[I]$. This contradicts order five. Thus the same
exponent calculation yields cylinders in two settings where the
obstructions to isomorphism are different.

\subsection{Why the product hypothesis matters}

Take $S=U$ in Theorem~\ref{main}. Replacing $X\times T$ there
by a locally trivial principal $T$-bundle over $X$ would, for $X=S$
and the bundle $P$, imply $P\simeq_U Q$ from the displayed cylinder
isomorphism. This is false. It remains false over the nonaffine base
$U\times\PP^1$ after pullback, since a section given by a point of
$\PP^1$ pulls any proposed isomorphism back to $U$. Even for products
the last common factor cannot in general be canceled. In the proof,
the missing step would be to find a primitive kernel vector for a map
$\Z\to\Z$, which can be injective. The construction uses split
coordinates throughout and gives no descent assertion for nonsplit
tori.

\clearpage
\section{Formal verification in Lean}\label{formal}

The accompanying Lean~4 development \texttt{LaurentCancellation}
uses Lean and mathlib version 4.36.0. The source code and verification
instructions are available at
\begin{center}
\url{https://github.com/satoof2/laurent-cancellation}
\end{center}
The development formalizes the common
coordinate and its fiber at $1$ in Theorem~\ref{main}, including
compatibility with base change for fixed choices of bases, and the
shortening result of Corollary~\ref{short}. The formal proof of
Proposition~\ref{aff} deduces the affine statement from the scheme
theorem by relative spectrum.

For Proposition~\ref{zero}, the formalization takes the line bundles
and the order and power relations in~\eqref{data} as input. It proves
$P\simeq_U Q$ and constructs a matrix $M\in\SL_n(\Z)$ carrying the
first tuple of classes to the second. For every $s\geq 0$ the matrix
$M\oplus I_s$ does the same for the tuples extended by zeros.
A class $x$ of order $m$ has inverse $x^{m-1}$ in multiplicative
notation, so this calculation takes place in the group of units of
the monoid of line bundle classes under tensor product. It requires
no classification of $\Pic(U)$.

For Lemma~\ref{log}, Lean constructs the smooth proper compactification
with simple normal crossings boundary used in the proof and computes
the transcendence degree of its logarithmic canonical ring over
$\C$ as $\kappa+1$. This gives logarithmic Kodaira dimension $\kappa$
for that pair. Independence of the choice of compactification is
outside the formalization. Lean also proves the descent assertion
for arbitrary isomorphisms of the interiors over $\C$, using the first
logarithmic canonical system. For the punctured bundles associated
to $\OO(1)|_U$ and $\OO(r)|_U$ in the sharp example, the formal proof of nonisomorphism
uses a separate argument with affine cones.

\clearpage
\bibliographystyle{plain}
\raggedright
\bibliography{refs}
\end{document}